\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[margin=28mm,top=26mm,bottom=28mm,footskip=14mm]{geometry}
\usepackage{enumitem,needspace,setspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={A proof of Bessy's conjecture on path partitions in digraphs},
  pdfauthor={Jifu Lin and Hechao Liu},pdfkeywords={digraphs, path partitions, independence number, strong connectivity, topological Hall theorem}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=3pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\claim}[2]{%
  \par\smallskip\Needspace{4\baselineskip}%
  \noindent\textbf{Claim~#1.} \emph{#2}\par\nobreak\smallskip}
\newcommand{\F}{\mathcal{F}}
\newcommand{\K}{\mathcal{K}}
\newcommand{\ext}[2]{\Gamma^-_{#1}(#2)}
\newcommand{\FF}{\mathbb{F}_2}
\newcommand{\arc}[2]{#1\to #2}
\title{\bfseries\Large A proof of Bessy's conjecture\\on path partitions in digraphs}

\author{Jifu Lin\thanks{School of Mathematical Sciences, East China Normal
University, Shanghai, China.\newline\mbox{Email: \nolinkurl{jifulin01@163.com}.}}
\and Hechao Liu\thanks{Corresponding author. School of Mathematics and
Statistics, Hubei Normal University, Huangshi 435002, P.R. China.
\mbox{Email: \nolinkurl{hechaoliu@yeah.net}.}}}
\date{}
\begin{document}
\maketitle
\vspace{-1.7em}
\begin{abstract}
We prove Bessy's conjecture that every strongly \(a\)-connected digraph
with independence number \(a\) admits a partition into \(a\) directed
paths with any prescribed set of \(a\) initial vertices.
The connectivity bound is sharp for every \(a\geq 2\).
More generally, let \(D\) be a digraph and let
\(\varnothing\ne S\subseteq V(D)\).
If every nonempty \(Y\subseteq V(D)\setminus S\) has at least
\(\alpha(D[Y])\) external in-neighbours, then \(D\) has a path
partition whose set of initial vertices is exactly \(S\).
The proof combines the topological Hall theorem with an acyclic
matching on the complex of directed forests.
\end{abstract}



\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 1pt minus 1pt}

\section{Introduction}

All digraphs are finite and loopless. Opposite arcs form a directed
cycle of length two. A \emph{path partition} of \(D\) consists of
vertex-disjoint directed paths covering \(V(D)\), with single vertices
allowed. Write \(\pi(D)\) for the minimum size of a path partition and
\(\alpha(D)\) for the maximum size of an independent set, that is,
a set spanning no arc. The Gallai--Milgram theorem
\cite{GM} states that \(\pi(D)\leq\alpha(D)\).
By splitting paths we can obtain exactly \(\alpha(D)\) paths.
For a strongly connected \(D\) with \(\alpha(D)>1\), Thomass\'e~\cite{Thomasse}
showed that \(\alpha(D)-1\) paths suffice when their starts are unrestricted.
When can we prescribe the initial vertices of an \(\alpha(D)\)-path partition?

Gallai and Milgram~\cite{GM} showed that any path partition
can be reduced to at most \(\alpha(D)\) paths without new initial vertices.
Their result for orientations applies here by discarding one unused arc
from each pair of opposite arcs. Bondy's path exchange lemma~\cite{Bondy}
reduces the number of paths by one whenever it exceeds \(\alpha(D)\),
without introducing new initial or terminal vertices. The choice of
initial vertices may still be forced. In a transitive tournament every
spanning path starts at the unique vertex of indegree zero.

\begin{conjecture}[Bessy~\cite{Bessy}]
If the strong vertex-connectivity
\(\kappa(D)\) is at least \(\alpha(D)\), then \emph{every} set of
\(\alpha(D)\) vertices is the set of initial vertices of a path
partition.
\end{conjecture}

Bessy~\cite{Bessy} proved the case \(\alpha(D)=2\). The condition comes from the theorem of Chv\'atal and
Erd\H{o}s~\cite{CE} that an undirected graph \(G\) of order at least
three is Hamiltonian if \(\kappa(G)\geq\alpha(G)\). In a digraph, a
Hamilton cycle allows us to prescribe any nonempty set of starts by
cutting the cycle just before each of them. This settles the case
\(\alpha(D)=1\), since a strongly connected digraph of order at least
two with no independent pair has a Hamilton cycle by the semicomplete
version of Camion's theorem~\cite{Camion,Bessy}.

For \(a=\alpha(D)\), Zhou and Gao~\cite{ZG}
obtained Bessy's conclusion in this way under the stronger assumption
\(\kappa(D)\geq c a^{10}\log^3(a+1)\) for an absolute constant \(c\).

A second motivation for Bessy's conjecture came from cycle coverings.
Bessy and Thomass\'e~\cite{BT} proved that the vertices of every strongly
connected digraph \(D\) can be covered by at most \(\alpha(D)\) directed
cycles, which may share vertices.
Under \(\kappa(D)\geq a\), Jackson and Ordaz~\cite{JO} proved that
\(D\) has a partition into directed cycles. Bessy~\cite{Bessy}
asked whether such a partition can always be chosen with the number of
cycles bounded by a function of \(a\) alone. Cutting these cycles works
only if each meets the prescribed set. Already for \(a=2\), a Hamilton
cycle~\cite{JOsurvey} or even a Hamilton path from a specified
vertex~\cite{Bessy} need not exist.

We prove Bessy's conjecture. Bessy~\cite{Bessy} already gave a
family showing that the connectivity bound is sharp. After
Corollary~\ref{cor:bessy} we give a different construction for every \(a\geq2\).

\paragraph{A local form of Bessy's conjecture.}
Suppose a path partition has initial vertex set \(S\). For any
nonempty \(Y\subseteq V(D)\setminus S\), the maximal segments of the
paths lying in \(Y\) partition the induced subdigraph \(D[Y]\) into
paths. Since no path starts in \(Y\), these segments have distinct
predecessors in the external in-neighbourhood \(\ext{D}{Y}\), the
set of vertices outside \(Y\) that send an arc into \(Y\). Hence
\[
    |\ext{D}{Y}|\geq\pi(D[Y]).
\]
Our main result shows that replacing \(\pi(D[Y])\) in this necessary
condition by its Gallai--Milgram upper bound gives a sufficient
condition.

\begin{theorem}\label{thm:local}
Let \(\varnothing\ne S\subseteq V(D)\). If
\begin{equation}\label{eq:local}
  |\ext{D}{Y}|\geq\alpha(D[Y])
  \qquad\text{for every nonempty }Y\subseteq V(D)\setminus S,
\end{equation}
then \(D\) has a path partition with initial vertex set exactly \(S\).
\end{theorem}

For independent \(Y\) the two bounds coincide. For general \(Y\),
\eqref{eq:local} can be stronger than necessary. On the path
\(s\to u\to v\to w\) with \(S=\{s\}\), the set \(Y=\{u,v,w\}\)
has one external in-neighbour and independence number two.

The first assertion below is Bessy's conjecture. Write
\(D-S=D[V(D)\setminus S]\) and put \(\alpha(\varnothing)=0\).
For \(k\geq1\), \(\kappa(D)\geq k\) means that \(|V(D)|>k\) and
deleting fewer than \(k\) vertices leaves \(D\) strongly connected.

\begin{corollary}\label{cor:bessy}
Let \(a=\alpha(D)\) and suppose that \(\kappa(D)\geq a\).
For any distinct vertices \(x_1,\ldots,x_a\), there is a path partition
\(P_1,\ldots,P_a\) in which \(P_i\) starts at \(x_i\) for each \(i\).
Moreover, if \(S=\{x_1,\ldots,x_a\}\) and \(B\subseteq V(D)\) satisfies
\(|B|\leq a-\alpha(D-S)\), we can require every vertex of \(B\)
to be a terminal vertex. No pairing between starts and ends is prescribed.
\end{corollary}

\begin{proof}
The empty digraph is immediate. Fix \(\varnothing\ne Y\subseteq V(D)\setminus S\).
If \(|\ext{D}{Y}|<a\), deleting \(\ext{D}{Y}\) leaves at least one
vertex of \(S\) and no path from it to \(Y\), contrary to
\(\kappa(D)\geq a\). Thus \(|\ext{D}{Y}|\geq a\).

Take \(B\) as in the statement, possibly empty. Delete all arcs
with tail in \(B\) to obtain \(D'\). Only vertices of
\(B\setminus Y\) can be lost from \(\ext{D}{Y}\), and removing
\(B\cap Y\) from any independent set of \(D'[Y]\) leaves an
independent set of \(D-S\). Thus
\[
   |\ext{D'}{Y}|\geq a-|B\setminus Y|
       \geq \alpha(D-S)+|B\cap Y|\geq\alpha(D'[Y]).
\]
Theorem~\ref{thm:local} gives a path partition of \(D'\) starting at
\(S\). Each vertex of \(B\) has outdegree zero, so it ends its path.
Vertices in \(B\cap S\) form singleton paths.
\end{proof}

To see sharpness, take \(a\geq2\) independent vertices and direct an
arc from each to a new vertex \(x\). Add a set \(U\) of \(a-1\) vertices,
each joined in both directions to every other vertex. Then
\(\alpha(D)=a\) and \(\kappa(D)=a-1\), since deleting \(U\) destroys
strong connectivity and retaining any vertex of \(U\) preserves it.
If the paths started at \(U\cup\{x\}\), the \(a\) independent vertices
would need distinct predecessors in \(U\).

\paragraph{Proof outline.}
We seek one arc entering each vertex outside \(S\), with distinct
tails and no directed cycle. For \(\varnothing\ne Y\subseteq V(D)\setminus S\), the
vertices of \(Y\) with no out-neighbour in \(Y\) form an independent
set. By \eqref{eq:local}, at least
\[
    |Y|-\alpha(D[Y])+|\ext{D}{Y}|\geq |Y|
\]
vertices send an arc into \(Y\). Hall's theorem~\cite{Hall} gives
distinct predecessors, but the chosen arcs may form directed cycles.

To exclude cycles we apply the topological Hall theorem to
\emph{directed forests}, arc sets with distinct tails and no directed
cycle. The \emph{roots} of a forest are its vertices of outdegree zero.
We pair forests in \(D[Y]\) that differ by one arc. The key property
is that the roots of each unmatched forest are independent in \(D[Y]\).
Each such forest has at least \(|Y|-\alpha(D[Y])\) arcs, one from
each non-root. Sections~\ref{sec:selection} and~\ref{sec:paths} show
how the external in-neighbours supply the remaining term in the count.
We construct the pairing in Section~\ref{sec:forests}.

\Needspace{9\baselineskip}
\section{Selecting arcs by their heads}\label{sec:selection}

Colouring each arc by its head turns our problem into one of finding
a forest with one arc of each colour outside \(S\) and no other arcs.
We give a general criterion for this selection.

A \emph{simplicial complex} \(\K\) is a finite family of sets, called
\emph{faces}, that contains the empty set and is closed under taking
subsets. Its vertex set is the union of its faces.
If the vertices are coloured, let \(\K_I\) consist of all faces
using only colours from \(I\).

An \emph{ordered matching} on \(\K\) lists all its faces, including
the empty face, in disjoint blocks. Each block is either a single
\emph{unmatched} face or a pair
\(F,F\cup\{e\}\) with \(e\notin F\). We require that
\emph{deleting any element of a face gives a face in the same block
or in an earlier block}.

Such a matching is acyclic in the sense of discrete Morse
theory~\cite{Morse}. Draw an arrow for each deletion and
reverse the arrows within pairs. Every arrow between blocks leads to
an earlier block, so there is no directed cycle.

\begin{lemma}\label{lem:selection}
Let the vertices of \(\K\) be coloured from a finite nonempty set \(C\).
Suppose that for every nonempty \(I\subseteq C\) there is an ordered
matching on \(\K_I\) in which each unmatched face has size at least
\(|I|\). Then some face of \(\K\) contains exactly one vertex of each
colour in \(C\).
\end{lemma}

\begin{proof}
By Meshulam's lemma \cite{Meshulam}, in the form over \(\FF\) given
in \cite[Proposition~2.6, arXiv version]{DGMM}, it suffices to prove
\[
  \widetilde H_{|I|-2}(\K_I;\FF)=0
  \qquad\text{for every nonempty } I\subseteq C.
\]
A chain over the two-element field \(\FF\) is a sum of faces of equal
size, with repeated terms cancelling in pairs. The boundary
\(\partial F\) sums all faces obtained by deleting one element of
\(F\). Extend \(\partial\) linearly. A singleton has boundary the empty
face, whose boundary is zero. Each double deletion occurs twice, so
\(\partial^2=0\).

Fix \(I\ne\varnothing\) and put \(j=|I|-1\). Since a face of size
\(j\) has dimension \(|I|-2\), we must show that every chain \(z\)
of \(j\)-element faces of \(\K_I\) with \(\partial z=0\) is a boundary.
For \(j=0\) this follows because the empty face must be paired with
a vertex.

For \(z\ne0\), consider the last block containing a term of \(z\).
It is a pair \(F,F\cup\{e\}\), since \(j<|I|\).
The larger face cannot occur in \(z\), since it would contribute
\(F\) to \(\partial z\) and no earlier block could cancel that term.
Thus \(F\) occurs in \(z\). Adding \(\partial(F\cup\{e\})\) cancels
\(F\), introduces only terms in earlier blocks and preserves the zero
boundary. Repetition reduces \(z\) to zero, expressing it as the
boundary of the sum of the larger faces used.
\end{proof}

\Needspace{10\baselineskip}
\section{From forests to paths}\label{sec:paths}

For a fixed set \(Y\) of heads we extend a matching on forests in
\(D[Y]\), adding the arcs from one external in-neighbour at a time.

\begin{lemma}\label{lem:choice}
Let \(E\) be a nonempty finite set disjoint from the vertices of \(\K\).
Allow each face of \(\K\) to take at most one extra element from \(E\).
Given an ordered matching on \(\K\), the enlarged complex has an ordered
matching in which each unmatched face is \(F\cup\{e\}\) for some
originally unmatched face \(F\) and some \(e\in E\).
\end{lemma}

\begin{proof}
Fix \(e_0\in E\). List the pairs \(F,F\cup\{e_0\}\) for \(F\in\K\)
in increasing order of \(|F|\), breaking ties arbitrarily. Deleting
\(e_0\) stays in the pair and any other deletion leads to an earlier
pair. For each \(e\in E\setminus\{e_0\}\), append a copy of the original
matching with \(e\) added to each face. Deleting \(e\) leads back to
the first list. All other deletions follow the original order.
\end{proof}

Write \(\F(D)\) for the complex of directed forests in \(D\).
This is Kozlov's complex of directed trees~\cite{Kozlov} with arcs
reversed relative to the convention in~\cite{Engstrom}.
We regard forests as spanning subdigraphs, so isolated vertices
are roots. A forest with \(r\) roots has exactly \(|V(D)|-r\) arcs.
The following lemma, proved in Section~\ref{sec:forests}, controls \(r\).

\begin{lemma}\label{lem:roots}
For every digraph \(D\), the complex \(\F(D)\) admits an ordered
matching in which the roots of each unmatched forest are independent
in \(D\). This holds also for digraphs with distinct parallel arcs.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:local} assuming Lemma~\ref{lem:roots}]
If \(S=V(D)\), take all one-vertex paths. Otherwise let \(\K\) be the
subcomplex of \(\F(D)\) consisting of forests with all arc heads outside \(S\).
Colour each arc by its head. Every colour in \(V(D)\setminus S\)
occurs by \eqref{eq:local} applied to singletons.

Fix a nonempty set \(Y\) of colours. Each face of \(\K_Y\) consists
of a forest in \(D[Y]\) and at most one arc from each \(x\in\ext{D}{Y}\)
into \(Y\). Conversely, every such choice gives a face. The new tails
are distinct and outside \(Y\). All heads lie in \(Y\), so no added
arc can lie on a directed cycle.

By Lemma~\ref{lem:roots}, each unmatched forest in the matching on
\(\F(D[Y])\) has at least \(|Y|-\alpha(D[Y])\) arcs.
Apply Lemma~\ref{lem:choice} with the arcs from \(x\) to \(Y\) for
each \(x\in\ext{D}{Y}\) in turn. By \eqref{eq:local}, every unmatched
forest \(F\) in the resulting matching on \(\K_Y\) satisfies
\[
   |F|\geq |Y|-\alpha(D[Y])+|\ext{D}{Y}|\geq |Y|.
\]
Lemma~\ref{lem:selection} gives a forest in \(\K\) with exactly one arc
entering each vertex outside \(S\). All indegrees and outdegrees are at
most one and there is no directed cycle. Its components are therefore
directed paths, and their initial vertices are precisely those in \(S\).
\end{proof}

\Needspace{10\baselineskip}
\section{Matching directed forests}\label{sec:forests}

Adding an arc \(\arc{u}{v}\) to a forest creates a cycle precisely
when \(v\) already reaches \(u\). We group forests according to the
paths that obstruct such additions at a fixed vertex \(u\).

\begin{proof}[Proof of Lemma~\ref{lem:roots}]
We induct on \(|V(D)|\), distinguishing parallel arcs by their labels.
If \(D\) has no arcs, leave its only forest unmatched. Otherwise
choose \(u\) with nonempty out-neighbourhood \(O\).

In a forest \(F\), each vertex has at most one outgoing arc.
Consequently each vertex that reaches \(u\) has a unique path to
\(u\), and these paths merge whenever they meet. Define a tree \(T\)
directed towards \(u\) as follows.
\begin{enumerate}
\item \emph{Some vertex of \(O\) does not reach \(u\).}
  Take the union of the paths to \(u\) from \emph{all} vertices that
  reach \(u\). We call this the \emph{full tree}.
\item \emph{Every vertex of \(O\) reaches \(u\).}
  Take the union of the paths to \(u\) from \emph{only} the vertices
  in \(O\). We call this the \emph{minimal tree}.
\end{enumerate}
Include \(u\) even if \(T\) has no arcs. Group forests by the rule
used and the labelled tree \(T\), and write \(W=V(D)\setminus V(T)\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
    vertex/.style={circle,draw,inner sep=0pt,minimum size=15pt,font=\small},
    branch/.style={-{Stealth[length=5.5pt,width=4.6pt]},line width=1.3pt},
    extra/.style={-{Stealth[length=5.5pt,width=4.6pt]},densely dashed,line width=.7pt}]
  \foreach \i/\kind in {0/Full tree,1/Minimal tree}{
    \begin{scope}[xshift=\i*6.0cm]
      \node[vertex] (p) at (0, .88) {\(p\)};
      \node[vertex] (q) at (0, 0)   {\(q\)};
      \node[vertex] (x) at (0,-.88) {\(x\)};
      \node[vertex] (w) at (1.65,0) {\(w\)};
      \node[vertex] (u) at (3.30,0) {\(u\)};
      \draw[branch] (p) -- (w);
      \draw[branch] (w) -- (u);
      \ifnum\i=0
        \draw[branch] (x) -- (w);
      \else
        \draw[branch] (q) -- (w);
        \draw[extra] (x) -- (w);
      \fi
      \node at (1.65,-1.48) {\small\kind};
    \end{scope}
  }
\end{tikzpicture}
\caption{Two forests in the same digraph, where \(O=\{p,q\}\).
Solid arcs form \(T\). Adding \(\arc{q}{w}\) makes \(q\) reach \(u\).
The arc \(\arc{x}{w}\) remains in the forest but drops out of \(T\).}
\label{fig:trees}
\end{figure}

\claim{1}{We can order the classes so that deleting
  an arc of \(T\) moves a forest to an earlier class. All other deletions
  keep it in the same class.}

List full trees first, in increasing order of size, breaking ties
arbitrarily. Then list minimal trees in any order. Deleting an arc of
a full tree prevents its tail from reaching \(u\) and creates no new
path, so the full tree shrinks. Each arc of a minimal tree lies on
the unique path to \(u\) from some vertex of \(O\). Deleting it
forces rule~\textup{(i)}. In either case a deletion outside \(T\)
preserves all defining paths and cannot create new ones.

It remains to order the blocks within each class. By Claim~1 we
need only check deletions outside \(T\).

\claim{2}{We can match each class defined by a full tree so
  that the roots of every unmatched forest form an independent subset of \(W\).}

Let \(E\) be the set of arcs from \(u\) to \(W\). Rule~\textup{(i)}
gives \(O\cap W\ne\varnothing\), so \(E\ne\varnothing\).
An arc from \(W\) into \(T\) would give its tail a path to \(u\).
Every vertex of \(T\) except \(u\) already has an outgoing arc, and
an arc from \(u\) into \(T\) would close a cycle. Thus each forest
in the class has the form
\[
  A(T)\cup H\cup J,\qquad
  H\in\F(D[W]),\quad J\subseteq E,\quad |J|\leq 1.
\]
Here \(A(T)\) is the arc set of \(T\). Conversely, every such union
belongs to the class, since it contains no cycle and gives no vertex
of \(W\) a path to \(u\).

Apply induction to \(D[W]\), then Lemma~\ref{lem:choice} to \(E\).
Adding \(A(T)\) to each face preserves the order for deletions
outside \(T\). In each unmatched forest, \(J\) contains one arc and
\(H\) is unmatched. Thus the roots are exactly those of \(H\), which
are independent in \(D[W]\) and hence in \(D\).

For a minimal tree we must also allow arcs from \(W\) into \(T\).

\claim{3}{If \(T\) is the minimal tree, the class
  corresponds to the forests of a smaller digraph, with the same roots.}

Every out-neighbour of \(u\) reaches \(u\) in \(T\), so \(u\) is a
root. All other vertices of \(T\) already have outgoing arcs.
Form \(D'\) from \(D[W]\) by adding \(u\) as a sink. For each arc
from \(W\) into \(T\), add an arc with the same tail and label
but with head \(u\). For instance, the dashed arc in
Figure~\ref{fig:trees} becomes \(\arc{x}{u}\).

Removing the tree arcs and redirecting the remaining arcs gives
a bijection from the class to \(\F(D')\). To invert it, recover the
original heads from the labels and restore \(T\). In either direction
any cycle would have to lie in \(W\), since following the arcs from
any vertex of \(T\) leads to the root \(u\). The restored tree fixes
all paths from \(O\) to \(u\), so the forest belongs to the given class.
The vertices of \(W\cup\{u\}\) retain their outdegrees, and all removed
vertices had outgoing tree arcs. Thus the roots are unchanged.
Deleting any arc outside \(T\) commutes with the bijection.

Since \(T\) contains \(u\) and the nonempty set \(O\), induction
applies to \(D'\). Transfer its matching through the bijection in
the same block order. As \(u\) has no out-neighbour in \(W\),
\(D'\) contains \(D[W\cup\{u\}]\). Thus any set of roots independent
in \(D'\) is independent in \(D\).

Claims~2 and~3 give the required lists within each class. Claim~1
shows that their concatenation is an ordered matching on \(\F(D)\).
\end{proof}

\section*{Declaration of generative AI use}
Generative AI tools were used to assist in exploring proof strategies, simplifying proofs, and drafting and revising this manuscript.

\Needspace{9\baselineskip}


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt plus 1pt minus 1pt}

\bibitem{Bessy}
S.~Bessy, Paths partition with prescribed beginnings in digraphs:
A Chv\'atal--Erd\H{o}s condition approach,
\href{https://doi.org/10.1016/j.disc.2007.07.113}{\emph{Discrete Math.}
\textbf{308} (2008), 4108--4115}.

\bibitem{BT}
S.~Bessy and S.~Thomass\'e, Spanning a strong digraph by \(\alpha\)
circuits: A proof of Gallai's conjecture,
\href{https://doi.org/10.1007/s00493-007-2073-3}{\emph{Combinatorica}
\textbf{27} (2007), 659--667}.

\bibitem{Bondy}
J.~A.~Bondy, A short proof of the Chen--Manalastas theorem,
\href{https://doi.org/10.1016/0012-365X(94)00173-1}{\emph{Discrete Math.}
\textbf{146} (1995), 289--292}.

\bibitem{Camion}
P.~Camion, Chemins et circuits hamiltoniens des graphes complets,
\emph{C. R. Acad. Sci. Paris} \textbf{249} (1959), 2151--2152.

\bibitem{CE}
V.~Chv\'atal and P.~Erd\H{o}s, A note on Hamiltonian circuits,
\href{https://doi.org/10.1016/0012-365X(72)90079-9}{\emph{Discrete Math.}
\textbf{2} (1972), 111--113}.

\bibitem{DGMM}
J.~A.~De Loera, X.~Goaoc, F.~Meunier and N.~H.~Mustafa,
The discrete yet ubiquitous theorems of Carath\'eodory, Helly, Sperner,
Tucker, and Tverberg,
\href{https://doi.org/10.1090/bull/1653}{\emph{Bull. Amer. Math. Soc.}
\textbf{56} (2019), 415--511}.
See also \href{https://arxiv.org/abs/1706.05975v3}{arXiv:1706.05975v3}.

\bibitem{Engstrom}
A.~Engstr\"om, Complexes of directed trees and independence complexes,
\href{https://doi.org/10.1016/j.disc.2008.09.033}{\emph{Discrete Math.}
\textbf{309} (2009), 3299--3309}.

\bibitem{Morse}
A.~Engstr\"om, Upper bounds on the Witten index for supersymmetric
lattice models by discrete Morse theory,
\href{https://doi.org/10.1016/j.ejc.2008.05.004}{\emph{European J. Combin.}
\textbf{30} (2009), 429--438}.

\bibitem{GM}
T.~Gallai and A.~N.~Milgram,
Verallgemeinerung eines graphentheoretischen Satzes von R\'edei,
\href{https://acta.bibl.u-szeged.hu/29471/1/math_021_fasc_003_004_181-186.pdf}{\emph{Acta Sci. Math. (Szeged)}
\textbf{21} (1960), 181--186}.

\bibitem{Hall}
P.~Hall, On representatives of subsets,
\href{https://doi.org/10.1112/jlms/s1-10.37.26}{\emph{J. London Math. Soc.}
\textbf{10} (1935), 26--30}.

\bibitem{JO}
B.~Jackson and O.~Ordaz, A Chv\'atal--Erd\H{o}s condition for
\((1,1)\)-factors in digraphs,
\href{https://doi.org/10.1016/0012-365X(85)90169-4}{\emph{Discrete Math.}
\textbf{57} (1985), 199--201}.

\bibitem{JOsurvey}
B.~Jackson and O.~Ordaz, Chv\'atal--Erd\H{o}s conditions for paths and
cycles in graphs and digraphs. A survey,
\href{https://doi.org/10.1016/0012-365X(90)90130-A}{\emph{Discrete Math.}
\textbf{84} (1990), 241--254}.

\bibitem{Kozlov}
D.~N.~Kozlov, Complexes of directed trees,
\href{https://doi.org/10.1006/jcta.1999.2984}{\emph{J. Combin. Theory Ser.~A}
\textbf{88} (1999), 112--122}.

\bibitem{Meshulam}
R.~Meshulam, Domination numbers and homology,
\href{https://doi.org/10.1016/S0097-3165(03)00045-1}{\emph{J. Combin. Theory Ser.~A}
\textbf{102} (2003), 321--330}.

\bibitem{Thomasse}
S.~Thomass\'e, Covering a strong digraph by \(\alpha-1\) disjoint paths:
A proof of Las Vergnas' conjecture,
\href{https://doi.org/10.1006/jctb.2001.2055}{\emph{J. Combin. Theory Ser.~B}
\textbf{83} (2001), 331--333}.

\bibitem{ZG}
J.~Zhou and Y.~Gao, Arc-disjoint Hamilton cycles and \(k\)-linkedness
in digraphs of bounded independence number, preprint (2026),
\href{https://arxiv.org/abs/2612.29004v1}{arXiv:2612.29004v1}.

\end{thebibliography}
\end{document}